\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.05in,includefoot]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,pdftitle={Counterexamples to Nine Conjectures in Ring Theory and Nonassociative Algebra},pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title[Counterexamples to Nine Conjectures]{Counterexamples to Nine Conjectures in Ring Theory and Nonassociative Algebra}
\author{}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{January 2, 2027}
\begin{document}
\begin{abstract}
We give negative answers to nine questions, six recorded by 1982 and three in 1993.
Over principal ideal domains, retracts of free algebras in varieties defined by multilinear identities need not be free (Artamonov, 1982), even in the associative case (Cohn, 1982).
Finite-dimensionality of centralizers of noncentral elements modulo the center does not imply residual finite-dimensionality of two-step nilpotent Lie algebras over algebraically closed fields (Grishkov, 1982).
The locally nilpotent and antisimple radicals of weakly Noetherian associative, alternative and Jordan algebras need not be nilpotent (Zhevlakov, 1982).
The left annihilator of an element of a group algebra need not be finitely generated as a left ideal (Zalesskii, 1982).
A left hereditary ring need not have a nilpotent prime radical or a left hereditary quotient by that radical (Koifman, 1982).
For varieties of power-associative algebras, nilpotence of all finite-dimensional solvable members does not imply solvability of all nil members (Anderson, 1993).
For a PI-subalgebra of a restricted enveloping algebra in characteristic $p$, the least positive $n$ for which some power of the standard polynomial $S_{2n}$ is an identity need not be a power of $p$ (Petrogradsky, 1993).
In characteristic zero, linear dependencies realized separately under embeddings into finite-dimensional algebras over extension fields need not be realized simultaneously (Sapir, 1993).
\end{abstract}
\maketitle
\vspace{-2em}
\begingroup
\small\setcounter{tocdepth}{1}
\expandafter\def\csname ProblemTOC2\endcsname{Retracts of free algebras (Problems 2.4 and 2.53)}
\expandafter\def\csname ProblemTOC3\endcsname{Centralizers and residual finite-dimensionality (Problem 2.34)}
\expandafter\def\csname ProblemTOC4\endcsname{Locally nilpotent radicals (Problem 2.40)}
\expandafter\def\csname ProblemTOC5\endcsname{Left annihilators in group algebras (Problem 2.42)}
\expandafter\def\csname ProblemTOC6\endcsname{The prime radical of a left hereditary ring (Problem 2.49)}
\expandafter\def\csname ProblemTOC7\endcsname{Solvability of power-associative nil algebras (Problem 3.1)}
\expandafter\def\csname ProblemTOC8\endcsname{Standard polynomials on PI-subalgebras (Problem 3.60)}
\expandafter\def\csname ProblemTOC9\endcsname{Simultaneous linear dependence under embeddings (Problem 3.72)}
\let\OriginalTOCSection\tocsection
\renewcommand{\tocsection}[3]{%
  \OriginalTOCSection{#1}{#2}{\ifcsname ProblemTOC#2\endcsname
    \csname ProblemTOC#2\endcsname\else#3\fi}}
\tableofcontents
\endgroup
\vspace{-2.1em}
\section{Introduction}
The \emph{Dniester Notebook} \cite{dn} collects problems concerning rings, modules, and algebras. The first edition appeared in 1969, the second in 1976, and the third in 1982. The fourth edition (1993) reproduces the first two parts with minor changes and adds a third part of new problems. We address nine numbered problems from the second and third parts, organized into eight principal theorems; Problems 2.4 and 2.53 are treated together. The numbering throughout refers to the 1993 edition. The dates refer to the editions recording the problems, as described in the fourth edition's preface.

The questions treated here involve several distinct algebraic constructions. Artamonov and Cohn asked whether a retract of a free algebra is free. Asanuma's work \cite{asanuma87} on polynomial fibre rings and Gupta's cancellation counterexamples \cite{gupta14,cdgg21retracts} supply the commutative context; our explicit retraction in the associative variety is over a principal ideal domain. Grishkov's question concerns centralizers in two-step nilpotent Lie algebras. The example below uses alternating forms of unbounded rank together with cross-block brackets, rather than the ordinary infinite-dimensional Heisenberg algebra.

Zhevlakov's and Koifman's questions concern radicals under finiteness or heredity hypotheses. Zhevlakov had obtained nilpotence for locally nilpotent rings satisfying a chain condition \cite{zhevlakov1972}, while Drozd established structural results for hereditary rings with a finite decomposition of the identity into primitive orthogonal idempotents \cite{drozdHereditary}. We construct explicit examples with the original hypotheses. Zalesskii's question is about the finite generation of left annihilators in group algebras. The homology of wreath products computed by Blackburn \cite{blackburn1972} provides another route to a negative answer. Uyar also gave a direct counterexample accompanied by Lean code \cite{uyar2026}. We give a different group-ring construction.

Anderson and Kleinfeld studied the relations between nilness, solvability and nilpotence for power-associative algebras \cite{andersonkleinfeld1976,andersonkleinfeld1978}; the construction for Problem 3.1 is in a variety over a fixed finite field. Petrogradsky's problem concerns the least index of a standard polynomial with a power vanishing identically on a PI-subalgebra of a restricted enveloping algebra, in the setting of \cite{passman1990,petrogradsky1991}. Finally, Sapir's problem asks for simultaneous linear dependence of subsets under algebra embeddings.

\section{Retracts of free algebras}\label{sec:d253}

Problem 2.4 of the Dniester Notebook \cite[p.~30]{dn}, proposed by
V.~A. Artamonov, asks whether, over a principal ideal ring, every
retract of a free algebra in a variety of linear algebras defined by
multilinear identities is itself free in that variety.
Problem 2.53, proposed by P.~M. Cohn \cite[p.~36]{dn}, asks this for
free associative algebras and is explicitly stated as a special case
of Problem 2.4. Cohn later recorded a related question over fields, attributing it to W.~E. Clark \cite[Exercise~6.6(7$^\circ$), p.~373]{cohn2006}. Tronin \cite{tronin98} studied both problems.
In the commutative variety, Asanuma's nontrivial affine fibrations
\cite{asanuma87} already give a negative answer to Problem 2.4:
one of these algebras becomes a polynomial algebra after adjoining
one variable, and evaluation at zero exhibits it as a retract.
The corresponding counterexamples over fields of positive
characteristic follow from Gupta's work on cancellation
\cite{gupta14}; see also \cite[Remark~5.12]{cdgg21retracts}.
Here we construct a retract in the associative variety itself
over the principal ideal domain $\mathbb F_2[t]$.

\begin{theorem}\label{thm:d253}
Let $R=\mathbb F_2[t]$. The free associative $R$-algebra on three
generators has a retract which is not a free associative $R$-algebra.
The same holds in the variety of associative algebras without a
unit. Consequently Problems 2.4 and 2.53, with the coefficient
ring as in Problem 2.4, have negative answers.
\end{theorem}

We first prove the nonpolynomiality assertion in the case $(p,e,s,m)=(2,2,3,2)$ of Asanuma's theorem \cite[Theorem~5.1 and Corollary~5.3]{asanuma87}, as stated in \cite[Theorem~1.1(2)]{gupta14}. The argument is a specialization of Gupta's method \cite{gupta14}.

An additive-group action on a commutative algebra $C$ over a
field $k$ will be expressed by a $k$-algebra homomorphism
$\phi_T:C\to C[T]$ such that evaluation at $T=0$ is the identity
and $\phi_S\phi_T=\phi_{S+T}$. In the composition, $\phi_S$ acts
on the coefficients and fixes $T$. The action is nontrivial if
$\phi_T$ is not the inclusion, and $c\in C$ is invariant if
$\phi_T(c)=c$. When $C$ is a domain, the product of two nonzero
elements is invariant only if both factors are invariant:
the degree in $T$ of their product after applying $\phi_T$
is the sum of their individual degrees in $T$.

We recall the following elementary initial-term construction,
including its proof for use below.

\begin{lemma}\label{lem:d253initial}
Let $C$ be a finitely generated commutative domain over a field,
equipped with an integer-valued degree arising from a filtration,
with scalars of degree zero and $\deg(fg)=\deg(f)+\deg(g)$ for $fg\ne0$.
Suppose $C$ has a finite set of nonzero algebra generators such
that every nonzero element is a sum of scalar multiples of
monomials in these generators of degree at most its own degree.
A nontrivial additive-group action on $C$ induces a nontrivial
additive-group action on the associated graded ring $\operatorname{gr} C$
under which initial terms of invariant elements are invariant.
\end{lemma}

\begin{proof}
Write
$\phi_T(g)=g+\sum_{i>0}b_{gi}T^i$
for each algebra generator $g$. For a nontrivial action the set
of pairs $(g,i)$ with $i>0$ and $b_{gi}\ne0$ is finite and nonempty.
Set
\[
 d=\min_{g,i}\frac{\deg(g)-\deg(b_{gi})}{i},
\]
where the minimum ranges over this set. Multiply the original degrees
and $d$ by a common denominator to make $d$ an integer, and assign
degree $d$ to $T$. A polynomial in $T$ is assigned the maximum
of the degrees of its terms. The resulting associated graded ring
is $\operatorname{gr}(C)[T]$. Each $\phi_T(g)$ has degree at
most that of $g$; the monomial hypothesis gives the same bound for every
element of $C$. Hence $\phi_T$ induces a graded homomorphism
$\operatorname{gr}(C)\to\operatorname{gr}(C)[T]$.
The evaluation at $T=0$ and the substitution $T\mapsto S+T$
are filtered maps, assigning $S$ the same degree as $T$.
Passing the action identities to associated graded rings therefore
gives the two action identities. A term for which the minimum is
attained survives with positive $T$-degree, so the induced action
is nontrivial. For an invariant element its image equals itself
before passing to the associated graded ring, and its initial term
is consequently invariant. Rescaling the degrees does not change
the underlying associated graded ring.
\end{proof}

\begin{lemma}\label{lem:d253asanuma}
For $k=\mathbb F_2$, the algebra
\[
 C=k[t,a,b,c]/(t^2c+a^4+b+b^6)
\]
is not a polynomial algebra in two variables over $k[t]$.
\end{lemma}

\begin{proof}
Put $f=a^4+b+b^6$. Since $t^2c+f$ is primitive as a polynomial
in $c$ over the unique factorization domain $k[t,a,b]$, and is
irreducible over its fraction field, substitution $c=f/t^2$
embeds $C$ into $k[t,t^{-1},a,b]$. In particular $C$ is a
domain. Every element of $C$ can be written uniquely in the form
\begin{equation}\label{eq:d253normal}
 \sum_{n\ge0}h_n(a,b)t^n+
 \sum_{\substack{j\ge1\\0\le i<2}}
 h_{ij}(a,b)t^ic^j ,
\end{equation}
with finite sums. Existence follows by reducing $t^2c=f$,
and uniqueness follows on substituting $c=f/t^2$,
since the exponents $n\ge0$ and $i-2j<0$ of $t$ are distinct,
and $f^j\ne0$.

Suppose $C=k[t][r_1,r_2]$, where $r_1,r_2$ are algebraically
independent over $k[t]$. At least one of them, say $r_1$, is
not in $k[t,a,b]$, as $c$ is not in that subalgebra.
The assignments fixing $t,r_1$ and sending $r_2$ to
$r_2+T$ define a nontrivial additive-group action on $C$.

Give $(t,a,b,c)$ weights $(-1,0,0,2)$, respectively.
The relation is homogeneous and the expression
\eqref{eq:d253normal} verifies the monomial hypothesis of
Lemma~\ref{lem:d253initial}. The associated graded ring is
again $C$. The initial term of $r_1$, because $r_1\notin
k[t,a,b]$, has positive degree and is of the form
$t^ic^jh_{ij}(a,b)$ with $j>0$. There is only one summand of
\eqref{eq:d253normal} at this positive degree, since $2j-i$
determines $(i,j)$ for $i\in\{0,1\}$.
Apply Lemma~\ref{lem:d253initial}. In the resulting nontrivial
action, $t$ is still invariant, and $c$ is invariant by the
product-degree observation preceding that lemma.

Next use the degree on $C\subset k[t,t^{-1},a,b]$ induced by
weights $0,3,2$ on $(t,a,b)$, so $c$ has degree $12$. In
\eqref{eq:d253normal} the terms at different Laurent exponents
of $t$ cannot cancel. The leading part of $f$ is $a^4+b^6$,
and the leading part of each nonzero coefficient product
$h_{ij}(a,b)f^j$ in the Laurent expression is
the leading part of $h_{ij}(a,b)$ times $(a^4+b^6)^j$.
It follows that each expression \eqref{eq:d253normal}
satisfies the monomial hypothesis, and that the associated graded
ring is
\[
 D=k[t,a,b,c]/(t^2c+a^4+b^6).
\]
Indeed the four initial generator images satisfy this relation;
the normal forms \eqref{eq:d253normal} for $D$ are linearly
independent in $k[t,t^{-1},a,b]$ upon substituting
$c=(a^4+b^6)/t^2$, which proves that there are no further
relations. Lemma~\ref{lem:d253initial} gives a nontrivial action
on $D$ fixing both $t$ and $c$.

We show that no such action on $D$ exists. The elements $t,c$
are algebraically independent: after inverting $t$,
$c=(a^4+b^6)/t^2$ is transcendental over $k(t)$ in
$k(t)[a,b]$. Localizing at the nonzero elements of $k[t,c]$
extends the action to the domain
\[
 D_L=L[a,b]/(a^4+b^6+t^2c),\qquad L=k(t,c),
\]
and it remains nontrivial since localization is injective.
In $D_L$ put $d=(a^2+b^3)/t$. It satisfies $d^2=c$.
Therefore $\phi_T(d)^2=d^2$, whence $\phi_T(d)=d$ by
characteristic two and the domain property of $D_L[T]$.
The polynomial $X^2-c$ is irreducible over $L$ by the
$c$-adic valuation, so $M=L[d]$ is a subfield of $D_L$.
Eliminating the variable $d$ in the two equations
$d^2=c$ and $td=a^2+b^3$ gives
\[
 D_L=M[a,b]/(a^2+b^3+td).
\]
The action fixes $M$. Extend scalars to an algebraic closure
$\overline M$ of $M$; nontriviality again persists by injectivity.
Replacing $a$ by $a+\sqrt{td}$ identifies this ring with
$\overline M[A,B]/(A^2+B^3)$. This last ring is isomorphic to
$\overline M[s^2,s^3]$ under $A\mapsto s^3$, $B\mapsto s^2$:
it is spanned over $\overline M[B]$ by $1,A$, and the
even exponents and odd exponents in the images of these two
summands are disjoint.

For any algebraically closed field $K$ of characteristic two,
the cusp algebra $K[s^2,s^3]$ admits no nontrivial additive-group
action. Its fraction field is $K(s)$ and its integral closure
in that field is $K[s]$: the element $s$ is integral over
$K[s^2,s^3]$, and $K[s]$ is integrally closed. An automorphism
of the cusp algebra therefore extends to an automorphism of
$K[s]$, necessarily of the form $s\mapsto \alpha s+\beta$
with $\alpha\ne0$. Since $(\alpha s+\beta)^3$ belongs to
$K[s^2,s^3]$, its coefficient of $s$ must vanish.
This coefficient is $\alpha\beta^2$ in characteristic two,
so $\beta=0$.
If $\psi_T$ is an additive-group action on the cusp, evaluation
at each $\lambda\in K$ gives an automorphism, with inverse
provided by evaluation at $-\lambda$. Thus for every $\lambda$,
the images of $s^2$ and $s^3$ are nonzero scalar multiples of
$s^2$ and $s^3$, respectively. In the polynomials
$\psi_T(s^2),\psi_T(s^3)$, the coefficients of all other powers
of $s$ vanish at every $\lambda$ and are zero because $K$
is infinite. The two remaining coefficient polynomials in
$K[T]$ have no roots and hence are constant, equal to $1$ by
evaluation at zero. This makes the action trivial. The contradiction,
with $K=\overline M$, proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:d253}]
Write $k=\mathbb F_2$, and let $F=R\langle u,y,z\rangle$ be the
free associative algebra with unit and central coefficients in
$R=k[t]$. Define the polynomials
\[
 P(s)=s+s^6,\qquad Q(s)=s^4,\qquad
 H(v,w)=v+(v^2+w^3)^3
\]
where the last formula specifies a noncommutative polynomial.
We have
\[
 P(s)^2+Q(s)^3=s^2+s^{12}+s^{12}=s^2,
 \qquad H(P(s),Q(s))=s .
\]
Since all terms in this identity lie in a one-generator
subalgebra, it remains valid for arbitrary substitutions in
an associative $k$-algebra.

Put
\[
 V=P(u)+t^2y,\qquad W=Q(u)+t^2z,\qquad h=H(V,W).
\]
Modulo the ideal $t^2F$ we have $h=u$.
The differences $V-P(h)$ and $W-Q(h)$ therefore belong to
$t^2F$. Define an $R$-algebra endomorphism $e$ of $F$ on
its free generators by
\begin{equation}\label{eq:d253idem}
 e(u)=h,\qquad e(y)=\frac{V-P(h)}{t^2},\qquad
 e(z)=\frac{W-Q(h)}{t^2}.
\end{equation}
The divisions are well defined in $F$, with uniqueness because
the words in the three variables form a free $R$-module basis.
By construction,
\[
 e(V)=P(h)+t^2e(y)=V,\qquad
 e(W)=Q(h)+t^2e(z)=W,\qquad e(h)=h .
\]
It follows that $e^2(u)=e(u)$. Applying $e$ to
$t^2e(y)=V-P(h)$ gives $t^2e^2(y)=t^2e(y)$, so $e^2(y)=e(y)$;
the same calculation gives $e^2(z)=e(z)$.
Thus $e$ is idempotent and its image $B$ is a retract of $F$.

For an associative algebra $E$, write $E_{\rm ab}$ for its
quotient by the two-sided ideal generated by all commutators.
The retract maps $B\hookrightarrow F\twoheadrightarrow B$
induce split maps after abelianization. Consequently $B_{\rm ab}$
identifies with the image of $e_{\rm ab}$ in $F_{\rm ab}=R[u,y,z]$.
In the following calculations in this commutative ring and its
localization we use $V,W,h$ for the images of these elements.
Upon inverting $t$, the substitution from $(u,y,z)$ to $(u,V,W)$
has the inverse $y=(V-P(u))/t^2$, $z=(W-Q(u))/t^2$.
In particular $V$ and $W$ are algebraically independent over
$R$.

In the commutative polynomial ring $k[a,b]$, put
$f=a^4+b+b^6$ and let $J$ be the ideal generated by
$a-P(H(a,b))$ and $b-Q(H(a,b))$.
The substitution $(a,b)\mapsto(P(s),Q(s))$
annihilates $f$ and both generators of $J$.
In $k[a,b]/(f)$, writing $d=a^2+b^3$, we have
\[
 d^2=b,\qquad H(a,b)^2=a^2+d^6=a^2+b^3=d,
 \qquad H(a,b)^4=b,\qquad H(a,b)^6=d^3.
\]
In particular $P(H)=H+H^6=a$ and $Q(H)=H^4=b$.
These identities give mutually inverse homomorphisms
$k[a,b]/(f)\simeq k[s]$,
by the substitution above and $s\mapsto H(a,b)$.
They prove $J\subseteq(f)$. Conversely in $k[a,b]/J$
we have $a=P(H)$ and $b=Q(H)$ by definition. Since
$f(P(s),Q(s))=0$, the image of $f$ in $k[a,b]/J$ is zero;
thus $J=(f)$.

It follows from \eqref{eq:d253idem} and the fact that
$V,W$ are fixed by $e$ that
\[
 B_{\rm ab}
  =R\left[V,W,\frac{V-P(H(V,W))}{t^2},
                 \frac{W-Q(H(V,W))}{t^2}\right].
\]
Indeed the right-hand algebra contains the three generator images
of $e_{\rm ab}$ because $h=H(V,W)$; conversely each of its
generators belongs to the image.
Since $J=(f)$, the two fractions in this algebra are polynomial
multiples of $f(V,W)/t^2$. Conversely $f(a,b)$ is a
$k[a,b]$-linear combination of the two generators of $J$.
Hence
\[
 B_{\rm ab}=R[V,W,f(V,W)/t^2]
   \simeq k[t,a,b,c]/(t^2c+a^4+b+b^6).
\]
The asserted presentation follows from the algebraic
independence of $V,W$ and the substitution
$c=f(a,b)/t^2$: its kernel over the fraction field of
$k[t,a,b]$ is generated by $t^2c+f$, which is primitive
over the unique factorization domain $k[t,a,b]$.
Gauss's lemma gives the same kernel over $k[t,a,b]$.

If $B$ were free associative over $R$, its abelianization
would be a polynomial algebra over $R$. On inverting the
nonzero elements of $R$, the displayed abelianization has
transcendence degree two over $k(t)$, so the number of
polynomial generators would be two.
This contradicts Lemma~\ref{lem:d253asanuma}.

Finally all polynomials in \eqref{eq:d253idem} have zero
augmentation with respect to $u,y,z\mapsto0$. In the two
fractions this follows by applying augmentation before
cancelling $t^2$. The endomorphism thus restricts to an
idempotent endomorphism of the free associative algebra
without a unit, namely the ideal of words of positive length
in $F$. Its image is $B\cap\ker(\varepsilon)$, where
$\varepsilon:F\to R$ is the augmentation, and adjoining
a unit to that image recovers $B$. Freeness of the nonunital
image would imply freeness of $B$, which has been excluded.
Associativity is a multilinear identity, so this example
lies in the scope of both problems.
\end{proof}

\begin{remark}\label{rem:d253fibres}
Every fiber of this retract over a field is free of rank two.
Indeed, for any homomorphism $R\to K$ to a field the split
inclusion $B\hookrightarrow F$ stays split after base change,
and $B\otimes_RK$ identifies with the image of the corresponding
idempotent. If $t$ has nonzero image, the free generators
$(u,V,W)$ of $F\otimes_RK$ exhibit that image as the free algebra
on $V,W$.

If $t$ has zero image, let $L$ and $D$ denote left and right
multiplication by $u$. They commute. For a univariate polynomial
$S$ put
\[
 S^{[1]}(L,D)=\frac{S(L)-S(D)}{L-D}\in K[L,D].
\]
For a central variable $\epsilon$ with $\epsilon^2=0$, expansion
of powers in the associative algebra gives
$S(u+\epsilon x)=S(u)+\epsilon S^{[1]}(L,D)x$.
In particular put $p=P^{[1]}(L,D)$,
$q=Q^{[1]}(L,D)$.
Expanding $h$ modulo $t^4$, we obtain
$h=u+t^2(\alpha y+\beta z)\pmod{t^4F}$ with
$\alpha,\beta\in k[L,D]$, viewed in $K[L,D]$. Indeed,
the constant term of $V^2+W^3$ is $u^2$, and its first variation at
$V=P(u),W=Q(u)$ is the sum of
$(P(L)+P(D))y$ and
$(Q(L)^2+Q(L)Q(D)+Q(D)^2)z$.
Taking the first variation of its cube gives
\[
\begin{aligned}
 C_0&=L^4+L^2D^2+D^4,\\
 \alpha&=1+C_0(P(L)+P(D)),\\
 \beta&=C_0(Q(L)^2+Q(L)Q(D)+Q(D)^2).
\end{aligned}
\]
Using $H(P(u+\epsilon x),Q(u+\epsilon x))=u+\epsilon x$
and the linear independence of the words $u^ixu^j$ gives
$\alpha p+\beta q=1$.
Thus the specialized endomorphism $e_0$ sends
\[
 e_0(u)=u,\qquad
 e_0(y)=\beta g,\qquad
 e_0(z)=-\alpha g,\qquad g=qy-pz .
\]
It fixes $g$ by the displayed identity, since it fixes $u$,
and hence its image is $K\langle u,g\rangle$.
To check freeness, order words first by the number of
occurrences of $z$, then by length and finally lexicographically
with any fixed order of the letters.
This order is multiplicative. Since $p\ne0$ (its constant
coefficient is $1$), the leading word of $g$ has the form
$u^iz u^j$. Replacing a formal second generator by $u^izu^j$
gives an injective map of the free monoid on two generators
to the free monoid on $u,z$: the $z$'s determine the locations
of the substituted blocks, and each intervening run of $u$'s
recovers its original length by subtracting the known adjacent
prefix and suffix lengths. Distinct words in $u,g$ therefore
have distinct leading words, proving freeness.
\end{remark}

\section{Centralizers and residual finite-dimensionality}
\label{d234-sec}

Problem~2.34 of the Dniester Notebook, posed by A.~N. Grishkov and recorded by 1982 \cite[p.~33]{dn}, asks one to prove that a two-step nilpotent Lie algebra over an algebraically closed field is residually finite-dimensional if the centralizer of every noncentral element is finite-dimensional modulo the center. Recall that a Lie algebra over a field $k$ is residually finite-dimensional if the intersection of its ideals of finite codimension is zero. The ordinary infinite-dimensional Heisenberg Lie algebra is not residually finite-dimensional: a homomorphism that does not kill its central generator must be injective on arbitrarily large symplectic subspaces (see \cite[p.~113]{premets} for the finite-field setting in characteristic $p>3$). Its noncentral centralizers modulo the center are hyperplanes in an infinite-dimensional space.

\begin{theorem}
\label{d234-main}
Over every algebraically closed field $k$ there exists a Lie algebra $L$ of nilpotency class two such that
\[
\dim_k\bigl(C_L(x)/Z(L)\bigr)<\infty
\qquad\text{for every }x\in L\setminus Z(L),
\]
where $C_L(x)=\{y\in L:[x,y]=0\}$ and $Z(L)$ denotes the center, but the intersection of the ideals of finite codimension in $L$ has dimension one. In particular, $L$ is not residually finite-dimensional.
\end{theorem}

\begin{proof}
For each integer $n\geq 1$, let $V_n$ be a $2n$-dimensional $k$-vector space equipped with a nondegenerate alternating bilinear form $\omega_n$. Such a form is given, in a basis $e_1,\dots,e_n,f_1,\dots,f_n$, by
\[
\omega_n(e_r,e_s)=\omega_n(f_r,f_s)=0,
\qquad
\omega_n(e_r,f_s)=-\omega_n(f_s,e_r)=\delta_{rs}.
\]
Put
\[
V=\bigoplus_{n\geq 1}V_n,
\qquad
Z=kz\oplus\bigoplus_{1\leq i<j}(V_i\otimes_k V_j),
\qquad
L=V\oplus Z,
\]
where $z$ is a fixed basis element of the one-dimensional direct summand $kz$. Define a bracket by requiring $Z$ to be central and, for $u_i,v_i\in V_i$ and $v_j\in V_j$, setting
\[
[u_i,v_i]=\omega_i(u_i,v_i)z,
\qquad
[u_i,v_j]=u_i\otimes v_j\quad(i<j).
\]
Extend by bilinearity and skew-symmetry. Since all elements have finite support and the forms $\omega_i$ are alternating, this defines an alternating bilinear bracket on $L$. Its values lie in $Z$, so every iterated bracket $[[x,y],w]$ vanishes. Hence the Jacobi identity holds. Every pure tensor in each central tensor summand is a bracket, and $z$ is a bracket by nondegeneracy of $\omega_1$. Thus $[L,L]=Z\neq 0$ and $L$ has nilpotency class two.

Take $x=c+\sum_{i\in S}x_i$ with $c\in Z$, $S$ a nonempty finite subset of the positive integers and $0\neq x_i\in V_i$ for $i\in S$. For $j\notin S$ and an arbitrary $y=d+\sum_l y_l\in L$, the component of $[x,y]$ in the tensor summand indexed by $\{i,j\}$, for $i\in S$, equals
\[
\begin{cases}
x_i\otimes y_j,& i<j,\\
-y_j\otimes x_i,& j<i.
\end{cases}
\]
A pure tensor of two nonzero vectors over a field is nonzero: applying a linear functional with value $1$ on one factor recovers the other factor. Choosing $y$ to be a nonzero element of $V_j$ therefore shows $x\notin Z(L)$. Consequently $Z(L)=Z$.

If $y\in C_L(x)$, the same tensor components vanish for every $j\notin S$. As $x_i\neq0$, this forces $y_j=0$ for all such $j$. The projection $L\to V$ along $Z$ therefore induces an injection
\[
C_L(x)/Z(L)\longrightarrow\bigoplus_{i\in S}V_i.
\]
The target has dimension $2\sum_{i\in S}i$, proving the required centralizer condition.

Let $\phi:L\to H$ be a homomorphism of $k$-Lie algebras with $H$ finite-dimensional. Suppose $\phi(z)\neq 0$. For $0\neq u\in V_n$, nondegeneracy gives $w\in V_n$ with $\omega_n(u,w)=1$. Then
\[
[\phi(u),\phi(w)]=\phi([u,w])=\phi(z)\neq0,
\]
so $\phi(u)\neq0$. Hence $\phi$ is injective on $V_n$ for every $n$, contradicting $2n>\dim_k H$ for sufficiently large $n$. It follows that every finite-dimensional quotient of $L$ kills $z$.

To see that the intersection of the finite-codimensional ideals is precisely $kz$, take $x\notin kz$. In $L/kz$, the within-block brackets vanish. Choose a finite set $T$ of indices containing the support of the nonzero vector $x+kz$, including both indices of every tensor summand in its support. Projection onto
\[
\bigoplus_{n\in T}V_n\oplus
\bigoplus_{\substack{i<j\\i,j\in T}}(V_i\otimes_k V_j)
\]
preserves the bracket of $L/kz$: a cross-block bracket survives exactly when both indices are retained. Its image is finite-dimensional and the projection does not kill $x+kz$. Composing with the quotient $L\to L/kz$ gives a finite-dimensional image detecting $x$. This proves the claim about the intersection.
\end{proof}

\section{Zhevlakov's problem on locally nilpotent radicals}\label{sec:d240}

An algebra is called weakly Noetherian if its two-sided ideals satisfy the
ascending chain condition. Problem~2.40 of the Dniester Notebook \cite[p.~34]{dn}, posed by K.~A. Zhevlakov and communicated by I.~P. Shestakov, asks whether the locally nilpotent radical
(or the antisimple radical) of a weakly Noetherian associative, alternative
or Jordan algebra must be nilpotent. Zhevlakov had proved that a locally
nilpotent associative ring which itself satisfies the ascending chain condition on
two-sided ideals is nilpotent \cite{zhevlakov1972}. For alternative algebras with the ascending chain condition on two-sided ideals, Zhevlakov proved nilpotence of the Baer radical \cite[Section~12.3, Theorem~5]{zhevlakov1982}. Under the descending
chain condition on ideals contained in the given radical, there are also
nilpotence results for alternative algebras
\cite[Section~12.1, Theorem~1 and Corollary~1]{zhevlakov1982}.

An algebra is locally nilpotent if each of its finitely generated
subalgebras, without adjoining an identity, is nilpotent. For
nonassociative algebras, nilpotence means that all products of sufficiently
many elements, with any placement of parentheses, vanish.
The locally nilpotent radical is the largest locally nilpotent ideal.
The antisimple radical was introduced by Andrunakievich
\cite{andrunakievich1957}. We use the definition in
\cite[Section~8.3, Theorem~13]{zhevlakov1982}: it is the largest ideal
having no homomorphic image which possesses a least nonzero ideal
that is simple as an algebra. Here a simple algebra is required to
have nonzero square.

\begin{lemma}\label{d240:lem:simple}
A locally nilpotent algebra has no simple subalgebra with nonzero square (cf. \cite[Proposition~7.1]{zhevlakov1982}).
Consequently, a locally nilpotent algebra belongs to the antisimple radical
class.
\end{lemma}
\begin{proof}
Suppose that a locally nilpotent algebra $S$ is simple with $S^2\ne0$.
Take $a,b\in S$ with $c=ab\ne0$. Since the ideal generated by $c$ is
$S$, each of $a$ and $b$ is a finite linear combination of parenthesized
products of elements of $S$ containing a marked occurrence of $c$.
Indeed, the span of such products is precisely the ideal generated by $c$.
Multiplying these two expressions, we obtain an expression for $c$ in
which every summand has at least two marked occurrences of $c$.
Recursively substituting this expression for each marked occurrence of
$c$, we express $c$ as a linear combination of products of length at least
$2^r$ for every $r\ge1$. All these products involve only the finitely
many elements occurring in the initial expressions for $a$ and $b$.
By local nilpotence the subalgebra generated by these elements is
nilpotent, so $c=0$, a contradiction.

Subalgebras and homomorphic images of locally nilpotent algebras are
locally nilpotent. Thus no homomorphic image of a locally nilpotent
algebra can have a least nonzero ideal which is simple with nonzero
square.
\end{proof}

\begin{theorem}\label{d240:thm}
There exists a unital weakly Noetherian associative $\mathbb Q$-algebra
$R$ such that its locally nilpotent and antisimple radicals coincide
and are not nilpotent. The same is true of the special Jordan algebra
$R^+$ with product $x\circ y=(xy+yx)/2$. In particular, all three
cases of Problem~2.40 have negative answers.
\end{theorem}

\begin{proof}
For $n\ge1$, put
\[
 k_n=n+2,\qquad d_1=3,\qquad d_{n+1}=d_nk_n,
 \qquad C_n=\mathbb Q[t_n]/(t_n^{k_n}),\qquad
 R_n=M_{d_n}(C_n).
\]
Let $J_n$ be the nilpotent $k_n\times k_n$ matrix with ones on the
superdiagonal and zeros elsewhere. Define
\[
 \varphi_n:R_n\longrightarrow R_{n+1},\qquad
 \sum_{j=0}^{k_n-1}A_jt_n^j\longmapsto
 \sum_{j=0}^{k_n-1}(A_j\otimes J_n^j)t_{n+1}^j,
 \qquad A_j\in M_{d_n}(\mathbb Q),
\]
where $\otimes$ denotes the Kronecker product of matrices.
The map preserves the unit. For coefficient matrices $A$ and $B$,
\[
 (A\otimes J_n^i)(B\otimes J_n^j)=AB\otimes J_n^{i+j}.
\]
Since $J_n^{k_n}=0$, multiplication followed by $\varphi_n$ gives
the same result as multiplication of the images. For each
$0\le j<k_n$, the matrix $J_n^j$ is nonzero and
$j<k_{n+1}$. Hence if $X\in R_n$ has first nonzero coefficient
in degree $m$, the image $\varphi_n(X)$ also has first nonzero
coefficient in degree $m$: the coefficient $A_m\otimes J_n^m$
is nonzero. In particular, $\varphi_n$ is injective.

Let $R=\varinjlim R_n$ under these embeddings, viewing the $R_n$
as nested subalgebras. For $0\ne x\in R$, define $v(x)$ to be
its least degree with nonzero coefficient at any stage which contains
$x$, and put $v(0)=\infty$. The preceding observation shows that
$v(x)$ is well defined. Taking a common stage for any two elements gives
\[
 v(x+y)\ge\min\{v(x),v(y)\},\qquad
 v(xy)\ge v(x)+v(y).
\]
In particular $v(x\circ y)\ge v(x)+v(y)$, where
$x\circ y=(xy+yx)/2$ is the product of $R^+$. Commutativity
is immediate, and the Jordan identity follows from
\[
 (x^2\circ y)\circ x=x^2\circ(y\circ x)
  =\tfrac14(x^2yx+yx^3+x^3y+xyx^2).
\]
For every integer $m\ge0$ set
\[
 I_m=\{x\in R:v(x)\ge m\}.
\]
The inequalities show that $I_m$ is an ideal in both $R$ and $R^+$.

We compute all ideals in both algebras. Fix a stage $n$ and
an element $X\in R_n$ of order $m<k_n$. Write $E_{ij}$ for the
matrix units of $R_n$. There is an entry $X_{ij}=t_n^m u$ of
$X$ with $u\in C_n^\times$, since a polynomial in $C_n$ with
nonzero constant coefficient is invertible. For every pair $p,q$,
\[
 E_{pi}XE_{jq}=t_n^m u E_{pq}.
\]
Multiplication by the scalar matrix $u^{-1}1$ and then by scalar
matrices $c1$, $c\in C_n$, shows that the associative ideal generated by
$X$ in $R_n$ contains $t_n^m c E_{pq}$ for every $p,q,c$.
As all entries of $X$ are divisible by $t_n^m$, this ideal is exactly
$t_n^mR_n$.

For the Jordan case, every ideal containing $X$ also contains
\[
 U_b(X):=2b\circ(b\circ X)-(b\circ b)\circ X=bXb
 \qquad (b\in R_n).
\]
If $i=j$, the element $U_{E_{ii}}(X)$ equals $t_n^muE_{ii}$.
If $i\ne j$, then
\[
 U_{E_{ji}}(X)=t_n^muE_{ji},\qquad
 U_{E_{ji}}(X)\circ E_{ij}=\frac{t_n^mu}{2}(E_{ii}+E_{jj}).
\]
Application of $U_{E_{ii}}$ to the latter isolates
$t_n^muE_{ii}/2$. In either case Jordan multiplication by a suitable
scalar matrix gives $t_n^mE_{ii}$. For each $p\ne i$,
\[
 (t_n^mE_{ii})\circ E_{ip}=\frac{t_n^m}{2}E_{ip},
 \qquad
 U_{E_{pp}}\!\left(\frac{t_n^m}{2}E_{ip}\circ E_{pi}\right)
   =\frac{t_n^m}{4}E_{pp}.
\]
Thus the ideal contains $t_n^mE_{pp}$ for every $p$.
Multiplication by $E_{pq}$ for $p\ne q$ then produces
$t_n^mE_{pq}/2$, and multiplication by $c1$ produces arbitrary
$C_n$-multiples. Since $t_n^mR_n$ is a Jordan ideal, the Jordan
ideal generated by $X$ in $R_n^+$ is also exactly $t_n^mR_n$.

Let $T$ be a nonzero ideal of $R$ or $R^+$. Choose $x\in T$
with $v(x)=m$ minimal among the nonzero elements of $T$. Then
$T\subseteq I_m$. For every $y\in I_m$, take a stage containing
both $x$ and $y$. The finite-stage calculation there shows that $y$
belongs to the ideal generated by $x$ in that stage, and hence to $T$.
It follows that $T=I_m$. Moreover, whenever $k_n>m$, the element
$t_n^m1\in R_n$ belongs to $I_m\setminus I_{m+1}$. Thus for both
algebras the entire ideal lattice consists of zero and the ideals
in the strictly decreasing chain
\[
 R=I_0\supsetneq I_1\supsetneq I_2\supsetneq\cdots .
\]
Any strict increase between nonzero ideals decreases their nonnegative
integer indices, so the ascending chain condition holds. The quotient
by $I_1$ in either algebra is simple and unital.

Every finite subset of $I_1$ is contained in $t_nR_n$ for some $n$.
Associative products of $k_n$ elements of $t_nR_n$ are zero.
Every Jordan product of $k_n$ elements, with any placement of
parentheses, expands into a linear combination of associative products
of $k_n$ elements, so is zero as well. Consequently $I_1$ is locally
nilpotent in both algebras. Given any integer $r\ge1$, choose $n$
with $k_n>r$. Then $t_n1\in I_1$ and its $r$-th power is
$t_n^r1\ne0$ under either multiplication. Therefore $I_1$ is not
nilpotent.

Since every proper ideal is contained in $I_1$ and the whole
algebra contains the unit, the locally nilpotent radical is $I_1$.
By Lemma~\ref{d240:lem:simple}, $I_1$ also belongs to the
antisimple radical class. The whole algebra does not belong to this
class, since its quotient by $I_1$ is simple and unital. The ideal
lattice therefore shows that the antisimple radical is exactly $I_1$
as well. The alternative case follows because every associative algebra
is alternative.
\end{proof}

\section{Left annihilators in group algebras}\label{d242section}

Problem 2.42 of the \emph{Dniester Notebook} \cite[p.~34]{dn}, attributed to A.~E.\ Zalesskii (recorded by 1982), asks whether the left annihilator of each element of a group algebra over a field is finitely generated as a left ideal. A negative answer can be deduced from Blackburn's 1972 computation of the homology of wreath products \cite{blackburn1972}; see the remark at the end of this section. Uyar gave a direct counterexample in the lamplighter group algebra, accompanied by Lean code \cite{uyar2026}. We give a different explicit example over $\mathbb Q$.

\begin{theorem}\label{d242theorem}
Let $G=\mathbb Z\wr\mathbb Z$ be the restricted wreath product. There exists an element of $\mathbb Q[G\times S_3]$ whose left annihilator is not finitely generated.
\end{theorem}

Write
\[
 G=A\rtimes\langle t\rangle,\qquad
 A=\bigoplus_{i\in\mathbb Z}\langle a_i\rangle,\qquad
 ta_it^{-1}=a_{i+1},
\]
where each $a_i$ and $t$ has infinite order. Put $x_i=a_i-1$, $B=\mathbb Q[A]$ and $R=\mathbb Q[G]$. The unique expression $at^n$ for each element of $G$, with $a\in A$ and $n\in\mathbb Z$, gives the skew Laurent polynomial description
\[
 B=\mathbb Q[a_i^{\pm1}\mid i\in\mathbb Z],\qquad
 R=B[t^{\pm1};\sigma],\qquad \sigma(a_i)=a_{i+1}.
\]
Here $tb=\sigma(b)t$ for $b\in B$. Let
\[
 K=\{(u,v)\in R^2: ux_0+v(t-1)=0\},
\]
a left $R$-submodule of $R^2$.

\begin{lemma}\label{d242kernel}
The left $R$-module $K$ is not finitely generated.
\end{lemma}

\begin{proof}
Write $u=\sum_n p_nt^n$ and $v=\sum_n q_nt^n$ with coefficients in $B$, all but finitely many of which vanish. Since $t^n x_0=x_nt^n$, the relation defining $K$ holds precisely when
\begin{equation}\label{d242recurrence}
 q_n-q_{n-1}=p_nx_n\qquad(n\in\mathbb Z).
\end{equation}
Summing over $n$ gives $\sum_n p_nx_n=0$. Conversely, for any finitely supported family $(p_n)$ satisfying this last relation, the formula $q_n=\sum_{j\le n}p_jx_j$ defines the unique finitely supported family $(q_n)$ satisfying \eqref{d242recurrence}: it is zero for $n$ below the support of $(p_n)$ and also for $n$ above that support.

Let $\epsilon:B\to\mathbb Q$ be the augmentation, given by $a_i\mapsto1$, and let $J=\ker\epsilon$. The classes $\bar x_i$ of $x_i$ in $J/J^2$ form a $\mathbb Q$-basis. Indeed, $J$ is linearly spanned by the differences $a-1$ for $a\in A$. The identities
\[
 ab-1=(a-1)+(b-1)+(a-1)(b-1),\qquad
 a^{-1}-1=-a^{-1}(a-1)
\]
show that every such difference is congruent modulo $J^2$ to a finite linear combination of the $x_i$. For independence, for each $i$ the substitution $a_i\mapsto1+z$, $a_j\mapsto1$ for $j\ne i$, defines a homomorphism $B\to\mathbb Q[z]/(z^2)$. It kills $J^2$ and maps $x_i$ to $z$ and all other $x_j$ to zero.

Reducing $\sum_n p_nx_n=0$ modulo $J^2$ gives $\sum_n\epsilon(p_n)\bar x_n=0$. Consequently $p_n\in J$ for every $n$. Write $p_n\equiv\sum_i c_{n,i}x_i\pmod{J^2}$ and associate to each $w=(u,v)\in K$ the finite set
\[
 D(w)=\{i-n:c_{n,i}\ne0\}\subseteq\mathbb Z.
\]
For $b\in B$ and $k\in\mathbb Z$, the coefficient of $t^{n+k}$ in $bt^ku$ is $b\sigma^k(p_n)$. Its class modulo $J^2$ is $\epsilon(b)\sum_i c_{n,i}\bar x_{i+k}$. Thus $D(bt^kw)\subseteq D(w)$, since $(i+k)-(n+k)=i-n$. As $D(w+w')\subseteq D(w)\cup D(w')$, any left $R$-linear combination of finitely many rows $w_1,\ldots,w_l$ has its set $D$ contained in $\bigcup_{j=1}^l D(w_j)$.

For each positive integer $d$, take $p_0=x_d$, $p_d=-x_0$ and $p_n=0$ otherwise. The relation $\sum_n p_nx_n=0$ follows from the commutativity of $B$. In fact the resulting row is
\[
 w_d=\left(x_d-x_0t^d,\ x_0x_d\sum_{n=0}^{d-1}t^n\right)\in K.
\]
It satisfies $D(w_d)=\{d,-d\}$. No fixed finite union of the sets $D(w_j)$ can contain all these sets, proving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d242theorem}]
Let $s=(12)$ and $r=(23)$ in $S_3$. The trivial, sign and standard representations define an algebra homomorphism
\[
 \Phi:\mathbb Q[S_3]\longrightarrow\mathbb Q\times\mathbb Q\times M_2(\mathbb Q).
\]
The standard representation is the permutation action on the plane of vectors with coordinate sum zero in $\mathbb Q^3$. In the basis $e_1-e_2,e_2-e_3$, the matrices of $s$ and $r$ are
\[
 U=\begin{pmatrix}-1&1\\0&1\end{pmatrix},\qquad
 V=\begin{pmatrix}1&0\\1&-1\end{pmatrix}.
\]
The four matrices $I,U,V,UV$ span $M_2(\mathbb Q)$, since the determinant of their coordinate matrix in the ordered basis of matrix units $E_{11},E_{12},E_{21},E_{22}$ is $3$. Define
\[
 e_+=\frac{1}{6}\sum_{g\in S_3}g,\qquad
 e_-=\frac{1}{6}\sum_{g\in S_3}\operatorname{sgn}(g)g.
\]
For $h\in S_3$, one has $he_+=e_+$ and $he_-=\operatorname{sgn}(h)e_-$. In the standard representation both averages therefore act by zero: the plane has no nonzero invariant vector, and the matrices $U,V$ have zero intersection of their $(-1)$-eigenspaces. In the one-dimensional representations, the images of $e_+$ and $e_-$ are respectively $(1,0)$ and $(0,1)$. Hence $\Phi$ is surjective; both sides have dimension six, so it is an isomorphism. Tensoring with $R$ yields
\begin{equation}\label{d242matrixblock}
 \mathbb Q[G\times S_3]\cong R\times R\times M_2(R).
\end{equation}
Put $e=1-e_+-e_-$. An explicit element of the group algebra is
\begin{equation}\label{d242element}
 X=e_++e_-+\frac{1}{3}e\bigl(x_0(1-s)+(t-1)(1+2s)\bigr)(1+r).
\end{equation}
In \eqref{d242matrixblock}, $e$ has coordinates $(0,0,I)$. The identities
\[
 (I-U)(I+V)=3E_{11},\qquad (I+2U)(I+V)=3E_{21}
\]
show that $X$ corresponds to $(1,1,M)$ with
\[
 M=\begin{pmatrix}x_0&0\\t-1&0\end{pmatrix}.
\]
Here the $G$ and $S_3$ factors commute, since they occur in the direct product.

The left annihilator of $X$ corresponds to $0\times0\times L$, where $L$ is the left ideal of $M_2(R)$ consisting of matrices whose two rows belong to $K$. Suppose $Y_1,\ldots,Y_l$ generate $L$ as a left ideal. For any $w\in K$, the matrix with first row $w$ and second row zero belongs to $L$, so it is a sum $\sum_{j=1}^l Z_jY_j$ for some $Z_j\in M_2(R)$. Its first row is a left $R$-linear combination of the $2l$ rows of the $Y_j$. These finitely many rows therefore generate $K$, contrary to Lemma~\ref{d242kernel}. Thus the left annihilator of \eqref{d242element} is not finitely generated.
\end{proof}

\begin{remark}
The non-finite generation in Lemma~\ref{d242kernel} can also be obtained from Blackburn's homology computation \cite{blackburn1972}; see also \cite[Corollary~4.4]{haebich1972} for the Schur multiplier of a wreath product with abelian base factors. For $G=\mathbb Z\wr\mathbb Z$ this computation gives
\[
 H_2(G;\mathbb Z)\cong\bigoplus_{d\ge1}\mathbb Z,
\]
since the two infinite cyclic factors have trivial Schur multiplier and the remaining tensor factors are indexed by pairs of integers $i<j$ modulo simultaneous translation, hence by $d=j-i$. In particular, $H_2(G;\mathbb Q)$ is infinite-dimensional. The elements $a_0,t$ generate $G$, and the identities $gh-1=(g-1)+g(h-1)$ and $g^{-1}-1=-g^{-1}(g-1)$ show that $x_0,t-1$ generate the augmentation ideal of $R$ as a left ideal. The resulting exact sequence
\[
 0\longrightarrow K\longrightarrow R^2\xrightarrow{\ (u,v)\mapsto ux_0+v(t-1)\ }R\longrightarrow\mathbb Q\longrightarrow0
\]
would, if $K$ were finitely generated, extend to a free resolution of the trivial left $R$-module $\mathbb Q$ with finite ranks through degree two. Tensoring with the trivial right module $\mathbb Q$ would then force $H_2(G;\mathbb Q)$ to be finite-dimensional. The matrix construction above turns this classical homological obstruction into the required annihilator of a single element.
\end{remark}

\section{The prime radical of a left hereditary ring (Problem 2.49)}
\label{d249sec}

Let \(P(R)\) denote the prime radical of an associative ring \(R\) with identity, i.e., the intersection of its two-sided prime ideals. A ring is left hereditary if every left ideal is projective.

Problem 2.49 in the Dniester Notebook \cite[p.~35]{dn}, posed by L.~A.~Koifman and recorded by 1982, asks whether \(P(R)\) is nilpotent and \(R/P(R)\) is left hereditary whenever \(R\) is left hereditary. The commentary attributes the affirmative answer in the absence of an infinite family of orthogonal idempotents to Drozd. Indeed, the structure theorem of Drozd \cite[Theorem~1, Proposition~1 and Theorem~2(a)]{drozdHereditary} yields both conclusions under the standing hypothesis of a finite primitive decomposition of the identity; the left-sided statement follows by passing to the opposite ring. Earlier, Small \cite[Theorem~4]{smallHereditary} established the heredity of the radical quotient for right Noetherian right hereditary rings (see also \cite[p.~25]{kirkmanKuzmanovichRadical}). Contrast this with the examples of Eilenberg, Nagao and Nakayama \cite[Corollary~11 and Proposition~12]{eilenbergNagaoNakayamaIV}, which concern quotients by the \emph{square} of the radical, and the examples of Kirkman and Kuzmanovich \cite[Examples~6--7]{kirkmanKuzmanovichRadical}, which concern rings of larger finite global dimension.

\begin{theorem}\label{d249main}
Over every field \(k\), there exists a unital left hereditary \(k\)-algebra \(R\) such that \(P(R)\) is not nilpotent and \(R/P(R)\) is not left hereditary. In fact, \(R/P(R)\) contains a nonprojective principal left ideal.
\end{theorem}

\begin{proposition}\label{d249notnil}
Over every field \(k\), there exists a unital left hereditary \(k\)-algebra whose prime radical is not nilpotent.
\end{proposition}

\begin{proof}
For \(n\geq 2\), let \(B_n\) be the algebra of upper triangular \(n\times n\) matrices over \(k\), and let \(J_n\) be its ideal of strictly upper triangular matrices. In the direct product of the \(B_n\), put
\[
D=\bigoplus_{n\geq2}B_n,\qquad R_1=k\cdot 1+D.
\]
Thus an element of \(R_1\) is an eventually scalar sequence of triangular matrices, with a single scalar for all but finitely many blocks.

First, each \(B_n\) is left hereditary. To see this, fix a left ideal \(I\subseteq B_n\). For \(1\leq i\leq n\), let \(U_i\subseteq k^n\) be the space of all \(i\)-th rows of matrices in \(I\). Left multiplication by the diagonal matrix unit \(E_{ii}\) shows that the rows in \(I\) can be chosen independently. Left multiplication by \(E_{i,i+1}\) shows that \(U_{i+1}\subseteq U_i\). Set \(U_{n+1}=0\), and choose a basis \(\mathcal B_j\) of a complement of \(U_{j+1}\) in \(U_j\), for each \(1\leq j\leq n\). Then \(U_i\) has basis \(\bigcup_{j\geq i}\mathcal B_j\). For \(v\in\mathcal B_j\), let \(I_v\) be the space of matrices having \(i\)-th row \(\lambda_i v\) for \(1\leq i\leq j\) and zero rows for \(i>j\). The map from \(B_nE_{jj}\) to \(I_v\) sending \(\sum_{i=1}^j\lambda_i E_{ij}\) to the matrix with rows \(\lambda_i v\) for \(i\leq j\) and zero rows for \(i>j\) is an isomorphism of left \(B_n\)-modules, because left multiplication acts on the coefficients \(\lambda_i\) by the same matrix multiplication on both sides. The independent row bases give
\[
I=\bigoplus_{j=1}^n\ \bigoplus_{v\in\mathcal B_j} I_v.
\]
Since \(E_{jj}\) is idempotent, every \(B_nE_{jj}\) is a direct summand of the regular module. Hence \(I\) is projective.

Write \(e_n\in R_1\) for the central idempotent supported at block \(n\), with entry \(1_{B_n}\) there. Let \(L\) be a left ideal of \(R_1\). If \(L\subseteq D\), then
\[
L=\bigoplus_{n\geq2} e_nL.
\]
Each \(e_nL\) is projective over \(B_n\), and hence over \(R_1\): a direct summand of a free \(B_n\)-module is a summand of a direct sum of copies of \(R_1e_n\).

If \(L\not\subseteq D\), choose \(x=\lambda1+d\in L\) with \(\lambda\in k^\times\) and \(d\in D\). Let \(F\) be the finite set of blocks supporting \(d\), and put \(e=1-\sum_{n\in F}e_n\). Since \(ex=\lambda e\), we have \(e\in L\). The central orthogonal projections \(e\) and \(e_n\) for \(n\in F\) decompose \(L\) as
\[
L=R_1e\oplus\bigoplus_{n\in F}e_n L.
\]
Again every summand is projective. Thus \(R_1\) is left hereditary.

Set \(N=\bigoplus_{n\geq2}J_n\). Each block ideal \(J_n\) is nilpotent and so is contained in every prime ideal of \(R_1\): if \(J^r=0\) for a two-sided ideal \(J\), then \(J^r\subseteq\mathfrak p\), and induction on \(r\), using primeness on \(JJ^{r-1}\), gives \(J\subseteq\mathfrak p\). Consequently \(N\subseteq P(R_1)\). For each \(n\) and each diagonal position \(1\leq i\leq n\), the map taking the \(i\)-th diagonal entry of the \(n\)-th block is a surjective ring homomorphism \(R_1\to k\). Its kernel is prime, and the intersection of all these kernels is precisely \(N\). Indeed, if all diagonal entries vanish, the eventual scalar vanishes as well, and every remaining nonzero block is strictly upper triangular. Thus \(P(R_1)=N\).

For each \(m\geq1\), in the block \(B_{m+1}\) the product \(E_{12}E_{23}\cdots E_{m,m+1}=E_{1,m+1}\) is nonzero. Each factor, regarded as a single-block element of \(R_1\), belongs to \(N\), so \(N^m\ne0\). Hence \(P(R_1)\) is not nilpotent.
\end{proof}

\begin{proposition}\label{d249notquotient}
Over every field \(k\), there exists a unital left hereditary \(k\)-algebra \(R_2\) such that \(P(R_2)^2=0\) and \(R_2/P(R_2)\) has a nonprojective principal left ideal.
\end{proposition}

\begin{proof}
Put \(A=k[t]\) and \(K=k(t)\). Consider the inclusions of \(k\)-vector spaces
\[
 W=\bigoplus_{j\geq1} A\ \subseteq\ V=\bigoplus_{j\geq1}K.
\]
For \(p\in A\), let \(M_p\in\operatorname{End}_k(V)\) be multiplication by \(p\) in each coordinate. Let \(T\) be the space of all finite-rank \(k\)-linear endomorphisms of \(V\) whose images are contained in \(W\). Define
\[
 R_2=\{M_p+f:p\in A,\ f\in T\}\subseteq\operatorname{End}_k(V),
\]
with composition as multiplication. Every element of \(R_2\) preserves \(W\), and \(T\) is a two-sided ideal: multiplication on either side by a polynomial operator or by an element of \(T\) leaves its elements of finite rank with image in \(W\). For \(p\ne0\), the multiplication \(M_p\) is bijective on the infinite-dimensional space \(V\), hence is not of finite rank. It follows that the map \(R_2\to A\), \(M_p+f\mapsto p\), is a well-defined surjective ring homomorphism with kernel \(T\).

\smallskip
\noindent\emph{Left heredity of \(R_2\).}
The space \(W\) is simple as a left \(R_2\)-module: for any \(w\ne0\) and \(z\in W\), there is a map of rank at most one in \(T\) taking \(w\) to \(z\). Fix \(w_0\in W\setminus\{0\}\) and \(\varphi\in\operatorname{Hom}_k(V,k)\) with \(\varphi(w_0)=1\). The map \(e_0(v)=\varphi(v)w_0\) belongs to \(T\) and satisfies \(e_0^2=e_0\). Evaluation at \(w_0\) gives an isomorphism of left \(R_2\)-modules
\[
 R_2e_0\longrightarrow W,\qquad r e_0\longmapsto r(w_0),
\]
since \(r e_0(v)=\varphi(v)r(w_0)\) and \(r(w_0)\) ranges over \(W\). Therefore \(W\) is projective.

The map
\[
 W\otimes_k\operatorname{Hom}_k(V,k)\longrightarrow T,\qquad
 w\otimes\psi\longmapsto (v\mapsto \psi(v)w)
\]
is an isomorphism of left \(R_2\)-modules. Surjectivity follows by expressing each finite-rank map in a basis of its image. For injectivity, write any tensor in terms of linearly independent vectors of \(W\); if its corresponding map vanishes, the coefficient functionals must all vanish. Taking a \(k\)-basis of \(\operatorname{Hom}_k(V,k)\), we see that \(T\) is a direct sum of copies of \(W\), and is both projective and semisimple. Every submodule \(U\subseteq T\) has a complement: choose by Zorn's lemma a maximal family of the given simple summands whose direct sum \(D_U\) has zero intersection with \(U\). If \(U+D_U\ne T\), a simple summand not contained in \(U+D_U\) has zero intersection with it and can be added to the family, a contradiction. Thus \(T=U\oplus D_U\), and \(U\) is projective.

Now consider \(a=M_p+f\in R_2\) with \(p\ne0\). Since \(M_p\) is invertible on \(V\), the equality \(M_p=a-f\) implies
\[
 V=a(V)+f(V).
\]
Choose a subspace \(C\subseteq f(V)\) complementary to \(a(V)\) in \(V\), by lifting a basis of \(V/a(V)\) from \(f(V)\). In particular, \(C\) is finite-dimensional and contained in \(W\). Let \(e\) be the projection onto \(C\) along \(a(V)\); then \(e\in T\) and \(e^2=e\). For \(r\in R_2\),
\[
 ra=0\quad\Longleftrightarrow\quad r|_{a(V)}=0
 \quad\Longleftrightarrow\quad r=re.
\]
Thus the left annihilator of \(a\) in \(R_2\) is \(R_2e\), and multiplication on the right by \(a\) induces an isomorphism \(R_2(1-e)\cong R_2a\). This principal left ideal is projective.

Let \(L\) be an arbitrary left ideal. If \(L\subseteq T\), projectivity follows from the preceding description of \(T\). Otherwise the image of \(L\) in \(A=k[t]\) is a nonzero principal ideal \((p)\), and we can choose \(a\in L\) with image \(p\). For any \(x\in L\) with image \(qp\), the element \(x-M_qa\) lies in \(L\cap T\). Hence
\[
 L=R_2a+(L\cap T).
\]
The submodule \(R_2a\cap T\) has a complement \(U\) in \(L\cap T\), so \(L=R_2a\oplus U\) is projective. This proves left heredity.

\smallskip
\noindent\emph{The prime radical.}
Restriction to \(W\) gives a surjective homomorphism
\[
 \rho:R_2\longrightarrow S
 =\{M_p|_W+g:p\in A,\ g\in\operatorname{Fin}_k(W)\}
 \subseteq\operatorname{End}_k(W),
\]
where \(\operatorname{Fin}_k(W)\) denotes the ideal of finite-rank endomorphisms of \(W\). The surjectivity follows by extending any \(g\in\operatorname{Fin}_k(W)\) to be zero on a vector-space complement of \(W\) in \(V\). For \(p\ne0\), the restriction \(M_p|_W\) is injective and has infinite rank. Thus no such restriction can be canceled by a finite-rank map, and
\[
 Q:=\ker\rho=\{f\in T:f|_W=0\}.
\]
Since every element of \(Q\) has image contained in \(W\) and vanishes on \(W\), we have \(Q^2=0\).

The ring \(S\) is prime. For \(x,y\in S\setminus\{0\}\), choose \(w,z\in W\) with \(y(w)\ne0\) and \(x(z)\ne0\). A rank-one endomorphism \(h\) of \(W\) sending \(y(w)\) to \(z\) belongs to \(S\), and \((xhy)(w)=x(z)\ne0\). In particular, the product of any two nonzero two-sided ideals of \(S\) is nonzero. Consequently \(Q\) is prime and, being nilpotent, lies in every prime ideal of \(R_2\). This proves \(Q=P(R_2)\) and \(R_2/P(R_2)\cong S\).

\smallskip
\noindent\emph{A nonprojective principal left ideal of \(S\).}
Let \(s=M_t|_W\) and \(H=\{b\in S:bs=0\}\). If \(b=M_q|_W+g\) with \(q\in A\) and \(g\in\operatorname{Fin}_k(W)\), then
\[
 bs=M_{qt}|_W+gs.
\]
As \(gs\) has finite rank, \(bs=0\) implies \(qt=0\) and hence \(q=0\). We obtain
\[
 H=\{g\in\operatorname{Fin}_k(W):g(tW)=0\}.
\]
It follows that \(\bigcap_{g\in H}\ker g=tW\). Indeed, for \(w\notin tW\), choose a linear functional on \(W/tW\) nonzero at \(w+tW\), and compose it with the quotient map and multiplication by a fixed nonzero vector in \(W\). The resulting rank-one map belongs to \(H\) and does not kill \(w\).

Suppose that \(Ss\) is a projective left \(S\)-module. The surjection
\[
 S\longrightarrow Ss,\qquad b\longmapsto bs
\]
then splits, so its kernel \(H\) is a direct summand of the regular left module. If \(\pi:S\to H\) is the corresponding module projection and \(e=\pi(1)\), then \(\pi(b)=be\) and \(\pi^2=\pi\) implies \(e^2=e\); hence \(H=Se\). The common kernel of the elements of \(Se\) equals \(\ker e\), since \(e\in Se\). But \(e\in H\) has finite rank, so \(\ker e\) has finite codimension in \(W\), whereas \(tW\) has infinite codimension because
\[
 W/tW\cong\bigoplus_{j\geq1}k.
\]
This contradicts \(\ker e=tW\). Thus \(Ss\) is not projective.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d249main}]
Take \(R=R_1\times R_2\) using the algebras of Propositions~\ref{d249notnil} and~\ref{d249notquotient}. The two central coordinate idempotents decompose any left ideal into a direct sum of left ideals of the factors. Projective modules over either factor remain projective over \(R\), since each factor is a direct summand of the regular module. Thus \(R\) is left hereditary.

The two factor ideals in \(R\) have zero product, so every prime ideal contains one of them and is the inverse image of a prime ideal of the other factor. Consequently
\[
 P(R)=P(R_1)\times P(R_2),\qquad
 R/P(R)\cong R_1/P(R_1)\times S.
\]
The first factor of \(P(R)\) is not nilpotent. The left ideal \(0\times Ss\) of the quotient is principal and is not projective: if it were a summand of a free module over the product, taking the second-coordinate projection of this splitting would exhibit \(Ss\) as a summand of a free \(S\)-module. This contradicts Proposition~\ref{d249notquotient}.
\end{proof}

\section{Anderson's problem (3.1)}\label{d301:section}

For a possibly nonassociative algebra $C$ over a field $k$, let $C^m$ denote the span of all products of $m$ elements with arbitrary bracketings. The derived powers are $C^{(0)}=C$ and $C^{(j+1)}=(C^{(j)})^2$. The algebra is nilpotent if $C^m=0$ for some $m$ and solvable if $C^{(j)}=0$ for some $j$. It is power-associative if the subalgebra generated by any one element is associative, and strictly power-associative if this property holds after every field extension. A power-associative algebra is nil if every element is nilpotent. Subalgebras here need not contain a unit.

Anderson's problem \cite[Problem 3.1, p.~47]{dn} asks whether every nil algebra in a variety of power-associative algebras is solvable, provided every finite-dimensional solvable algebra in the variety is nilpotent. Anderson and Kleinfeld \cite{andersonkleinfeld1976,andersonkleinfeld1978} studied the corresponding relations between nilness, solvability and nilpotence in the more specialized setting of $2$-varieties (in which the square of every ideal is an ideal). Finite-dimensional nonsolvable power-associative nil algebras themselves occur in \cite{correahentzel2001}. The pertinent extra requirement here concerns all solvable algebras in the variety.

\begin{theorem}\label{d301:main}
For every finite field $k$ there is a variety of $k$-algebras consisting of strictly power-associative nil algebras such that every solvable member $C$ satisfies $C^3=0$, but containing a five-dimensional simple algebra $A$ with $A^2=A$.
\end{theorem}

We use a general observation about varieties generated by finite simple algebras. For a $k$-algebra $S$, write $\operatorname{var}_k(S)$ for the class of $k$-algebras satisfying all polynomial identities of $S$ over $k$.

\begin{lemma}\label{d301:variety}
Let $S$ be a simple $k$-algebra with finitely many elements and $S^2=S\ne 0$. Suppose every proper subalgebra $C$ of $S$ satisfies $C^3=0$. Then every solvable member of $\operatorname{var}_k(S)$ satisfies $C^3=0$.
\end{lemma}

\begin{proof}
For $m\geq1$, let $T$ be the subalgebra of the finite direct power $S^{S^m}$ generated by the $m$ coordinate functions on $S^m$. Each element of $T$ is the evaluation function of a nonassociative polynomial over $k$ in $m$ variables. Two polynomials give the same function if and only if their difference is an identity of $S$. Given an $m$-generated member $C$ of $\operatorname{var}_k(S)$ with specified generators, evaluation on those generators therefore gives a well-defined surjective homomorphism $T\to C$.

Divide the coordinates of $T\subset S^{S^m}$ into two sets, according as its projection onto the coordinate is $S$ or a proper subalgebra. Let $P,N$ be the projections of $T$ onto the respective products. The first projection $P$ is a subdirect product of finitely many copies of $S$. Every such product is isomorphic to a direct power of $S$: indeed, project onto all but the last factor, and let $K$ be the kernel, considered as a subspace of the last copy of $S$. Surjectivity onto that copy implies that $K$ is an ideal of $S$. For $K=0$ the projection is an isomorphism. For $K=S$ all vectors supported in the last factor belong to the product, so subtracting these from arbitrary lifts identifies the product with the direct product of its projection and $S$. Induction proves the assertion (including the zero product). In particular $P^2=P$.

The second projection satisfies $N^3=0$, since it lies in a product of proper subalgebras of $S$. The image of $T^{(2)}=(T^2)^2$ under projection onto $P$ is $P$, and its image in $N$ is zero since $(N^2)^2\subseteq N^3=0$. Hence $T^{(2)}=P\times 0$ inside $P\times N$. Subtracting this subspace from arbitrary lifts of elements of $N$ gives $T=P\times N$.

If a quotient of $T$ is solvable, the image of the perfect factor $P$ must vanish: its square equals itself, so it lies in every derived power of the quotient. Thus every finitely generated solvable member factors through $N$ and has cube zero. A subalgebra of a solvable algebra is solvable. Applying the finitely generated case to the subalgebra generated by any three elements proves both triple-product identities in every solvable member.
\end{proof}

We now construct an algebra to which Lemma~\ref{d301:variety} applies. Let $E=ke\oplus kf$ and $U=ku\oplus kv$ be paired by the bilinear pairing
\[
\langle e,u\rangle=\langle f,v\rangle=1,
\qquad
\langle e,v\rangle=\langle f,u\rangle=0.
\]
Write $\det(h,g)$ for the determinant of the coordinate columns of $h,g\in E$ in the basis $(e,f)$, and define the isomorphism $L:E\to U$ by $L(ae+bf)=av-bu$. Thus $\langle h,L(h)\rangle=0$. Choose $J\in\operatorname{End}_k(E)$ with irreducible quadratic characteristic polynomial. Such a map exists by viewing the quadratic extension of $k$ as $E$ and taking multiplication by an element outside $k$. In particular, $J$ is invertible and $Jh\notin kh$ for every nonzero $h\in E$. Over $\mathbb F_5$, for example, one may take $Je=f$, $Jf=2e$.

Set $A=E\oplus kz\oplus U$ and define multiplication, for $h,g\in E$, $r,s\in k$, and $a,b\in U$, by
\begin{equation}\label{d301:mult}
(h+rz+a)(g+sz+b)
 =sJh-rJg+(\langle h,b\rangle-\langle g,a\rangle)z
  +\det(h,g)u+sL(h).
\end{equation}
For $x=h+rz+a$ this gives
\begin{equation}\label{d301:powers}
x^2=rL(h),\qquad x(x^2)=(x^2)x=(x^2)^2=0.
\end{equation}
Indeed, upon substituting $x^2=rL(h)\in U$ into \eqref{d301:mult}, only the pairing terms can contribute to $x(x^2)$ and $(x^2)x$. Since $\langle h,L(h)\rangle=0$, these products vanish, as do all products of two elements of $U$. Hence the subalgebra generated by $x$ is contained in the span of $x,x^2$, with associative multiplication and cube zero. The calculation is valid over every scalar extension, so $A$ is strictly power-associative and nil. Moreover $zh=-Jh$ and $hz+zh=L(h)$ for $h\in E$, while $eu=z$. These products span $A$, proving $A^2=A$.

\begin{lemma}\label{d301:simple}
The algebra $A$ is simple, and every proper subalgebra of $A$ has cube zero.
\end{lemma}

\begin{proof}
For a subalgebra $C\subseteq A$, let $R$ be its image under the projection $A\to E\oplus kz$ and let $K=C\cap U$.

If $R=E\oplus kz$, for each $h\in E$ there is an element of $C$ of the form $h+z+a$ with $a\in U$. Its square is $L(h)$, so $K=U$. Surjectivity onto $E\oplus kz$ then gives $C=A$.

Suppose $R$ is a plane containing $z$. It equals $kh+kz$ for some $0\ne h\in E$. Multiplying a lift of $z$ by a lift of $h$ gives horizontal component $-Jh$ in $E$, contradicting $Jh\notin kh$. If $R$ is a plane not containing $z$, it is the graph of a linear form $\ell:E\to k$. A lift of $h+\ell(h)z$ has square $\ell(h)L(h)$. When $\ell\ne0$, take $h_0$ with $\ell(h_0)=1$ and a nonzero $h_1\in\ker\ell$. The squares corresponding to $h_0,h_0+h_1$ span $U$ because these two vectors form a basis. This gives $U\subseteq C$, and multiplying a lift with nonzero horizontal component by a suitably paired element of $U$ gives a nonzero multiple of $z$, contradicting the graph condition. When $\ell=0$, the product of a lift of $h\in E$ with any $b\in K$ is $\langle h,b\rangle z$, which must be zero. Nondegeneracy of the pairing gives $K=0$. But the product of lifts of $e$ and $f$ equals $u+\lambda z$ for some $\lambda\in k$. If $\lambda\ne0$ its projection is outside $R=E$; if $\lambda=0$ it belongs to $C\cap U=0$. Both alternatives are impossible.

Consequently, for a proper subalgebra $C$, the dimension of $R$ is at most one. If $R\subseteq kz$, then $C\subseteq kz\oplus U$ and all products vanish. Otherwise $R=k(h+rz)$ with $h\ne0$, and $C=kx+K$ for a lift $x=h+rz+a$. For $b\in K$, the products $xb,bx$ are multiples of $z$ by \eqref{d301:mult}; their membership in $C$ forces them to vanish since $z\notin R$. We also have $K^2=0$, and $x^2$ belongs to $K$ by \eqref{d301:powers}. Hence $C^2\subseteq K$ and $KC=CK=0$, giving $C^3=0$.

Let $I$ be a proper two-sided ideal. If it contains an element with a nonzero horizontal component $h\in E$, multiplication by elements of $U$ produces a nonzero multiple of $z$ in $I$. The image of $I$ in $E\oplus kz$ would then have dimension at least two. Thus $I\subseteq kz\oplus U$. For $rz+a\in I$ with $r\ne0$, the product $(rz+a)e$ has horizontal component $-rJe\ne0$, a contradiction. Hence $I\subseteq U$, and pairing a nonzero element of $I$ with $E$ would produce $z\in I$. It follows that $I=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d301:main}]
The polynomial identities $x(x^2)=(x^2)x=(x^2)^2=0$ hold in every member of $\operatorname{var}_k(A)$ by \eqref{d301:powers}. Their partial linearizations hold there as well: substitute an arbitrary formal linear combination $\sum_i t_i x_i$ in each identity, where the $t_i$ commute, and take coefficients in the $t_i$. The calculations in \eqref{d301:powers} are valid over the polynomial ring $k[t_1,\ldots,t_m]$, so every such coefficient is an identity of $A$. In any extension of scalars of a member, an element is a finite linear combination of elements of that member with coefficients in the extension field. Expanding the three identities shows that they still hold, by the coefficient identities. Thus all members of $\operatorname{var}_k(A)$ are strictly power-associative and nil. Lemmas~\ref{d301:variety} and \ref{d301:simple} give the required cube-zero property for every solvable member. The algebra $A$ itself is simple and satisfies $A^2=A\ne0$, so it is not solvable.
\end{proof}

The fixed-field condition on the variety is essential to this construction. For instance, over a splitting field of the characteristic polynomial of $J$, choose $h$ with $Jh=\lambda h$, where $h\ne0$ and $\lambda\ne0$. The subalgebra with basis $z,h,L(h)$ has nonzero products
\[
hz=\lambda h+L(h),\qquad zh=-\lambda h.
\]
Its square is spanned by $h,L(h)$ and has zero multiplication, but iterated left multiplication by $z$ sends $h$ to $(-\lambda)^m h$ for every $m\ge1$. It is solvable and not nilpotent. Thus strict power-associativity is preserved by scalar extension, whereas the solvable-implies-nilpotent property is a property of the fixed-field variety.

\section{Petrogradsky's problem (3.60)}\label{d360:section}

Let $S_m$ denote the standard polynomial in $m$ noncommuting variables,
\[
S_m(X_1,\ldots,X_m)
   =\sum_{\sigma\in\mathfrak S_m}\operatorname{sgn}(\sigma)
                X_{\sigma(1)}\cdots X_{\sigma(m)}.
\]
An associative algebra is PI if it satisfies a nonzero polynomial identity. Passman \cite{passman1990} characterized restricted enveloping algebras satisfying polynomial identities; Petrogradsky \cite{petrogradsky1991} gave a criterion over perfect fields. The question in \cite[Problem 3.60, p.~54]{dn} concerns a PI-subalgebra $R$ of a restricted enveloping algebra in characteristic $p$: if $n$ is the least positive integer for which $S_{2n}^m=0$ holds identically on $R$ for some positive integer $m$, must $n$ be a power of $p$?

\begin{theorem}\label{d360:main}
There is a three-dimensional restricted Lie algebra $\mathfrak g$ over $k=\mathbb F_3$ and a five-dimensional unital subalgebra $R\subseteq u(\mathfrak g)$ for which the least positive integer $n$ such that $S_{2n}^m=0$ is an identity for some $m\ge1$ is $2$.
\end{theorem}

\begin{proof}
The truncated-polynomial representation below is the rank-one case of Petrogradsky's Example~1 \cite[pp.~89--90]{petrogradsky1991}. We identify its matrix quotient with a direct factor and take a corner.
Put $V=k[t]/(t^3)$ and let $D,T$ be the derivative and multiplication by $t$ on $V$, respectively. Differentiation descends to $V$ because $\operatorname{char}k=3$. On the basis $(1,t,t^2)$ one has
\[
[D,T]=I,\qquad D^3=T^3=0.
\]
Indeed the first identity follows from the product rule, and both triple compositions vanish on this basis. The operators $D,T,I$ are linearly independent: an equation $aD+bT+cI=0$ applied to $1$ gives $b=c=0$, and application to $t$ gives $a=0$.

Let $\mathfrak g=kD\oplus kT\oplus kI$ with the commutator bracket. This subspace is closed under the cube operation in $\operatorname{End}_k(V)$. To see this, using $DT=TD+I$ gives
\begin{align*}
D^2T+DTD+TD^2&=(TD^2+2D)+(TD^2+D)+TD^2=0,\\
DT^2+TDT+T^2D&=(T^2D+2T)+(T^2D+T)+T^2D=0.
\end{align*}
These expressions are the two mixed coefficients in $(aD+bT)^3$. Since $I$ commutes with both operators and the characteristic is three, we obtain
\[
(aD+bT+cI)^3=c^3I.
\]
Thus $\mathfrak g$ is a restricted Lie algebra, with the restricted power induced by the associative cube in $\operatorname{End}_k(V)$.

Write $B=u(\mathfrak g)$ for its restricted enveloping algebra and let $x,y,z$ be the images of $D,T,I$. By definition, in this associative algebra the commutator of two Lie generators is their Lie bracket and the cube of a Lie generator equals its restricted cube. In particular
\begin{equation}\label{d360:relations}
xy-yx=z,\qquad z\text{ central},\qquad
x^3=y^3=0,\qquad z^3=z.
\end{equation}
Moving $z$ to the left and replacing each $yx$ by $xy-z$ expresses every word as a linear combination of ordered monomials $z^l x^i y^j$. Each replacement decreases the number of inversions between $x$ and $y$ or decreases their total number. The remaining relations reduce the exponents to $0\le i,j,l\le2$.

For $a\in k=\{0,1,-1\}$ set $e_a=1-(z-a)^2$. In $k[Z]/(Z^3-Z)$ the polynomial $1-(Z-a)^2$ has value $1$ at $a$ and value $0$ at the other two roots of $Z^3-Z$. Hence these three polynomials are orthogonal idempotents, sum to $1$, and satisfy $(Z-a)(1-(Z-a)^2)=0$ modulo $Z^3-Z$. Substitution of $z$ shows that $e_a$ are central orthogonal idempotents in $B$, with $ze_a=ae_a$, and that
\begin{equation}\label{d360:blocks}
B=e_0B\oplus e_1B\oplus e_{-1}B,qquad
e_aB=\operatorname{span}_k\{e_a x^i y^j:0\le i,j\le2\}.
\end{equation}

The restricted representation on $V$ induces an algebra homomorphism $B\to\operatorname{End}_k(V)$ sending $x,y,z$ to $D,T,I$. It sends $e_1$ to $I$, so the image of $e_1B$ contains $D,T,I$. Index the basis $(1,t,t^2)$ by $0,1,2$, and denote its matrix units by $E_{ij}$. The operator $TD$ has distinct eigenvalues $0,1,2$, and consequently
\[
P_i=\prod_{0\le j\le2,\ j\ne i}\frac{TD-jI}{i-j}
=E_{ii}
\quad (0\le i\le2)
\]
lies in the image. For $i=0,1$, the products satisfy
\[
P_{i+1}TP_i=E_{i+1,i},\qquad
P_iDP_{i+1}=(i+1)E_{i,i+1}.
\]
The coefficients $1,2$ are invertible. Combining these adjacent off-diagonal units gives every $E_{ij}$. The image of $e_1B$ is therefore $M_3(k)$, and by the upper bound of nine spanning monomials in \eqref{d360:blocks}, the restricted map $e_1B\to M_3(k)$ is an isomorphism.

For completeness, the assignment $(x,y,z)\mapsto(-D,T,-I)$ also comes from a restricted representation: the commutator relation is $[-D,T]=-I$, and the cube of $-aD+bT-cI$ is $-c^3I$. It identifies $e_{-1}B$ with $M_3(k)$ by the same matrix-unit calculation and dimension bound. The assignment $(x,y,z)\mapsto(X,Y,0)$ in the commutative algebra $k[X,Y]/(X^3,Y^3)$ respects the Lie bracket and the restricted cube of every element of $\mathfrak g$. It maps $e_0B$ onto that nine-dimensional algebra. Thus $\dim_k B=27$.

Let $f\in e_1B$ be the idempotent corresponding to $E_{00}+E_{11}$. Since $f=e_1 f$, we have $fBf=f(e_1B)f\simeq M_2(k)$. The subspace
\[
R=fBf+k(1-f)
\]
is a unital subalgebra of $B$: the two summands annihilate each other and each is a subalgebra. Multiplication on the left by $f$ is the identity on $fBf$ and zero on $k(1-f)$, so the sum is direct; moreover $1-f\ne 0$ since its image in $M_3(k)$ has rank one. Thus $R\simeq M_2(k)\times k$ with unit $1$.

The standard polynomial $S_4$ vanishes on $M_2(k)$. Indeed it is multilinear and alternating, so it suffices to evaluate it on the basis $I,E_{11},E_{12},E_{21}$ of $M_2(k)$ (now using the matrix-unit indices $1,2$). In any fixed relative order of the three nonidentity entries, the four positions of $I$ yield the same product with coefficients alternating in sign; these coefficients sum to zero. The scalar factor $k$ also satisfies $S_4=0$, since all the factors commute and the sum of signs of the permutations is zero. Thus $S_4$ is an identity on $R$, a particular case of the classical standard matrix identity \cite{amitsurlevitzki1950}.

On the other hand, take $(E_{12},0),(E_{21},0)$ in $M_2(k)\times k$. Since
\[
S_2((E_{12},0),(E_{21},0))
       =(E_{11}-E_{22},0)=(\operatorname{diag}(1,-1),0),
\]
no positive power of this value vanishes. Therefore $n=2$ is minimal, and $2$ is not a power of $3$.
\end{proof}

\section{Simultaneous linear dependence in algebra embeddings}
\label{d372-sec}

In Problem~3.72 of the Dniester Notebook, submitted by M.~V. Sapir among the new problems of the 1993 edition \cite[p.~55]{dn}, the base field $k$ has characteristic zero. Given a $k$-algebra $R$ that embeds in a finite-dimensional algebra over an extension of $k$, Sapir asks whether there is a single such embedding in which every collection of elements that can become linearly dependent under some such embedding is linearly dependent. He asks in particular whether two finite subsets that become dependent separately can be made dependent simultaneously.

\begin{theorem}
\label{d372-main}
For every field $k$ of characteristic zero there is a finitely generated commutative unital $k$-algebra $R$ with two two-element subsets $U_1,U_2$ satisfying the following properties:
\begin{enumerate}
\item For each $j=1,2$ there is a field extension $K_j/k$ and a $k$-algebra embedding of $R$ into a two-dimensional $K_j$-algebra such that the image of $U_j$ is linearly dependent over $K_j$.
\item There is no field extension $F/k$ and no $k$-algebra embedding of $R$ into an $F$-algebra $A$ under which both $U_1$ and $U_2$ become linearly dependent over $F$.
\end{enumerate}
When $k=\mathbb Q$, such an algebra $R$ can be chosen to have dimension four over $k$. This gives a negative answer to both questions in Problem~3.72.
\end{theorem}

\begin{proof}
Let $t$ be an indeterminate over $k$ and set $R=k[t]\times k[t]$. This algebra is generated as a unital $k$-algebra by $(1,0),(t,0),(0,t)$. Put
\[
e=(1,1),\qquad b=(t,t),\qquad c=(t,-t),
\qquad
U_1=\{e,b\},\quad U_2=\{e,c\}.
\]
Take $K=k(t)$ and give $K\times K$ the usual $K$-algebra structure with coordinatewise multiplication. The inclusion $\iota_1:R\to K\times K$ satisfies $\iota_1(b)=t\iota_1(e)$. On the other hand, the field automorphism $\sigma:K\to K$ fixing $k$ and sending $t$ to $-t$ gives a $k$-algebra embedding
\[
\iota_2:R\longrightarrow K\times K,
\qquad (p,q)\longmapsto(p,\sigma(q)),
\]
for which $\iota_2(c)=t\iota_2(e)$. Both embeddings have finite-dimensional targets over $K$.

Suppose that $\phi:R\to A$ is a $k$-algebra embedding into an algebra over a field $F\supseteq k$ and that both pairs $\phi(U_1)$ and $\phi(U_2)$ are linearly dependent over $F$. Since $\phi(e)\neq0$, there are $\lambda,\mu\in F$ with
\[
\phi(b)=\lambda\phi(e),\qquad \phi(c)=\mu\phi(e).
\]
But
\[
b-c=(0,2t)\neq0,\qquad b+c=(2t,0)\neq0,
\qquad (b-c)(b+c)=0.
\]
Injectivity implies $\lambda-\mu\neq0$ and $\lambda+\mu\neq0$. By bilinearity of multiplication over $F$ and the identity $e^2=e$, we have
\[
0=\phi((b-c)(b+c))
=(\lambda-\mu)(\lambda+\mu)\phi(e),
\]
contradicting $\phi(e)\neq0$.

For $k=\mathbb Q$, use $K=\mathbb Q(\sqrt{2})$ and $R=K\times K$ in place of $k(t)$ and $k[t]\times k[t]$, respectively. Use $\sqrt{2}$ in place of $t$ and the nontrivial automorphism of $K/\mathbb Q$ in place of $\sigma$. The same computations apply, and $\dim_{\mathbb Q}R=4$. In either case no single embedding realizes both dependencies, let alone all realizable dependencies.
\end{proof}

\end{document}